\documentclass[11pt,a4paper]{article}
\usepackage[width=160mm,height=246mm,centering,headheight=14pt,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Parallel repetition for commuting-operator games on the binary parity plane},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={A dichotomy for binary answers and a strict asymptotic drop for finite games},
  pdfkeywords={parallel repetition, commuting operators, nonlocal games, GHZ, combinatorial lines}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\re}{Re}
\title{Parallel repetition for commuting-operator games\\on the binary parity plane}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle
\begin{abstract}
For every three-player game with binary answers and a positive
question law on the binary parity plane, the unrestricted
commuting-operator values \(p_n\) satisfy either \(p_1=1\) or
\(p_n\le e^{-cn}\) for some \(c>0\). Here \(p_n\) is the supremal
probability of winning \(n\) copies simultaneously, and the verifier
may be probabilistic. The \(41{,}500\) maximal Boolean tables with
nonempty rows and no deterministic solution form \(74\) orbits.
Only the eight full GHZ tables admit perfect play. Deleting one
legal reply from one row of uniform GHZ gives a game \(J\) with
\(p_n(J)\le e^{-\gamma n}\) for \(\gamma=25/135531648\). Outside an
exponentially rare event, winning forces a bias in one player's
answer word. Copying preserves this bias until a second-moment
estimate forces an unlikely pair correlation. The argument gives
exponential decay for single-cell punctures of \(k\)-player GHZ for
fixed \(k\ge3\). For the eleven-bit Hamming game \(D\), we obtain
\(52/81\le p_4(D)\le881/1323\) and \(\lim_n p_n(D)\le1/2\).
For finite Boolean games with at least two supported questions
and a winning reply to each, \(L(G)\le(v-\kappa)/(1-\kappa)\), where
\(L(G)\) is the limiting value, \(v\) the one-copy value and
\(\kappa\) the question collision probability.
\end{abstract}

\section{Introduction}\label{sec:intro}

Three players each receive one bit of a question chosen uniformly
from the binary parity plane
\[
    \mathcal Q=\{000,011,101,110\}.
\]
If the question is \((x,y,z)\), the players must return bits
\((a,b,c)\) with \(a+b+c=xy\) in \(\F_2\).
A deterministic strategy cannot satisfy all four equations. Adding
them counts every local answer twice and gives \(0=1\).
The Greenberger--Horne--Zeilinger (GHZ) state~\cite{GHZ} lets the
players win with certainty. Its usual measurements give each of the
four legal answers at a question with probability \(1/4\).

Now forbid just the answer \(000\) at question \(000\). In this
punctured game \(J\), independent GHZ measurements win with probability
\((15/16)^n\) in \(n\) rounds. This calculation gives a lower bound.
For an upper bound we must allow each player to see the entire local
question word before making a single measurement. Could the players
arrange for their losses to occur together? The parity equation alone
cannot rule this out: it still admits perfect play. The distinction
between replies of the same parity is what matters on \(\mathcal Q\).

\subsection{Model and results}

To distinguish individual replies, we record the verifier's decision
at each question and answer. A finite game \(G\) specifies a law \(\mu\)
on joint questions \(q\) and an acceptance probability \(V(q,a)\) for each
joint reply \(a\). A \emph{cell} is a pair \((q,a)\). The legal cells of a
Boolean verifier form a \emph{table}, with one row per question. An XOR
table prescribes the sum of the answer bits at each question and accepts
every reply with that sum. A deterministic solution assigns an answer to
each local letter so as to satisfy every supported row.

In \(n\) repetitions the questions are independent. Player \(j\)
chooses a positive operator-valued measure (POVM)
\((E^j_{a_j\mid q_j})_{a_j}\) for each whole local question word
\(q_j\), with whole answer words \(a_j\) as outcomes. The effects on
a common complex Hilbert space sum to the identity for each measurement
and commute across distinct players. With a unit vector \(\psi\),
the conditional probability of the joint answer is
\[
    \Pr(a\mid q)=\big\langle\psi,
    \big(\textstyle\prod_j E^j_{a_j\mid q_j}\big)\psi
    \big\rangle .
\]
We take inner products linear in the second variable. Any state
\(\phi\) on the generated algebra gives this form by completing the
algebra modulo null vectors for \(\phi(S^*T)\), acting by left
multiplication and taking the class of \(I\) as vector.
There is no dimension, trace or tensor factorization assumption.
Write \(p_n(G)\) for the supremum of the expected product of the \(n\)
acceptance probabilities, and \(p_0(G)=1\).

\begin{theorem}[Binary parity plane]\label{thm:main}
For the uniform punctured GHZ game,
\[
 p_n(J)\le e^{-\gamma n},\qquad
 \gamma=\frac1{128}\left(\frac5{1029}\right)^2
       =\frac{25}{135531648}. \tag{1}\label{eq:1}
\]
For every Boolean table with binary answers on uniform \(\mathcal Q\),
either \(p_1=1\) or, for every \(n\ge1\),
\[
    p_n\le \exp(-10^{-23}n). \tag{2}\label{eq:2}
\]
A table is perfect exactly when it has a deterministic solution or
is a relabeling of the full GHZ table above. The dichotomy extends
to all positive laws on the plane and all probabilistic verifiers,
with the rate in \eqref{eq:14} applied to the table of perfect cells.
Complementing one input bit gives the same result on the odd plane.
\end{theorem}

The finite count concerns the inclusion-maximal tables with
nonempty rows and no deterministic solution. There are \(41{,}500\)
such tables in \(74\) orbits. Eight tables form the full XOR orbit.
The other \(41{,}492\) tables in \(73\) orbits have non-XOR predicates.
In particular, every proper subtable of the full GHZ table has
exponential decay.

The puncture has a consequence visible to a single player. On a win
at \(000\), exactly two players return a one. Yet a player who sees
zero cannot tell which of two equally likely questions was asked.
Except on an exponentially small event, winning throughout therefore
forces an excess of ones in some player's replies at the zero setting.
We can now forget the puncture, provided we keep this restriction on
the player's word. Each elimination in Section~\ref{sec:bias} doubles
the number of sites subject to it. Eventually some pair must have a
large correlation, whereas parity expresses that correlation in terms
of the other sites' data and a conditionally fair sign. Keeping the
puncture as well gives a second proof with just two eliminations.

In a general table the other replies need not determine the missing
one. Counting both possible replies would overestimate the chance of
a win. Instead we assign vectors to the records and compare their
inner products. For \(71\) orbits, integer inequalities certify the
required gap. The remaining cases reduce to perfect play or to the
puncture. The bias argument itself extends to any fixed number of
players \(k\ge3\) once we allow products of signs on blocks of sites.

Beyond the parity plane, a drop in value can take several rounds to
appear. In the eleven-bit Hamming game \(D\), one uniformly chosen
player is inactive and the other two must give strings at distance
eight. We find \(p_1(D)=p_2(D)=p_3(D)=2/3\), a strict drop at four
copies and an asymptotic upper bound of \(1/2\). The same method gives
a strict asymptotic drop for every finite Boolean game of value below
one with at least two supported questions and a winning reply to each.
The unrestricted three-player commuting-operator parallel repetition
conjecture remains open, as does the question whether
\(\lim_{n\to\infty}p_n(D)=0\).

\subsection{Related work}

For classical strategies, Raz proved exponential parallel repetition
for two players~\cite{Raz}.
Dinur, Harsha, Venkat and Yuen~\cite{DHVY} extended the classical
argument to expanding multiplayer games. On \(\mathcal Q\) no two
distinct questions differ in just one letter, so the single-letter
graph has four isolated vertices. This explains the difficulty of
GHZ support for that method. Holmgren and Raz~\cite{HR} proved
polynomial decay for the classical GHZ game. Girish, Holmgren,
Mittal, Raz and Zhan gave a simpler proof~\cite{GHMRZ} and treated
all three-player games over a binary alphabet~\cite{GHMRZbinary}.
Braverman, Khot and Minzer~\cite{BKM} proved exponential decay
for GHZ. Liu, Lovett and Mittal~\cite{LLM} obtained a bound
\(\exp(-n^c)\) for gapped classical games with GHZ support and
arbitrary predicates.

Bhangale, Braverman, Khot, Liu and Minzer~\cite{BBKLM} studied
three-player XOR games whose question laws admit no nontrivial abelian
embedding into \((\mathbb Z,+)\).
Braverman and Minzer~\cite{BM} used a commuting relaxation of a
transformed game to prove classical exponential decay for multiplayer
XOR games. Mittal~\cite{Mittal} presents the general classical
multiplayer theorem via player cloning and a Ramsey argument.
The unpunctured game already separates the two notions of a gap:
its classical value is \(3/4\), but its commuting value is one.
For the Hamming game the relevant classical bound is the maximum
size \(c_{4,3}=52\) of a line-free set, due to D.\,H.\,J.
Polymath~\cite{Poly}. We give a short proof and exhibit a
distance-eight strategy attaining it.

For nonlocal games, Bavarian, Vidick and Yuen~\cite{BVY} proved
parallel repetition under an anchoring hypothesis.
In the two-player setting, Dinur, Steurer and Vidick~\cite{DSV} treated
entangled projection games, Jain~\cite{Jain} gave a conditional-relative-entropy
proof of a cubic entangled repetition bound, and Goel~\cite{Goel} proved cubic
threshold concentration for commuting strategies at fixed question law. For three-player
XOR games with entangled bias strictly below one in the tensor-product model, Zhao, Wang
and Huang~\cite{ZWH} proved exponential decay of the entangled XOR-repetition bias (distinct
from winning every copy); our results instead treat commuting-operator strategies and general non-XOR predicates on the punctured parity plane. Grouping two players here would disclose the whole question to that group and destroy the gap for \(J\).

Gu's three-player phase dichotomy~\cite[Theorems A and B]{Gu}
handles complete finite abelian sum predicates on arbitrary supports.
We use a form of Gu's collision inequality~\cite[Lemma 4]{Gu} that
keeps a restriction on a whole answer word. The distinction matters
here: at the zero question the puncture rejects \(000\) and accepts
\(011\), although the two sums agree. Restoring the full sum predicate
would restore perfect play. Gu also gives necessary conditions for
more general predicates~\cite[Theorem C]{Gu}.

Our theorem for locally identifiable components~\cite{PWlocal}
requires every player to recognize the component of the question.
Each letter on this plane occurs in two distinct singleton components.
Our result for multiplayer XOR games~\cite{PWxor} requires complete
parity predicates and does not cover \(J\). The present argument
uses both the geometry of this particular support and the individual
legal replies in each row.

\subsection{Two facts about word strategies}\label{sec:words}

A player's answers at different positions may be arbitrarily correlated.
The independence we use concerns the questions that player cannot see.
For any subset of players, POVM completeness makes the marginal of their
replies depend only on their own question words. Given their complete
question and answer words, the hidden questions therefore retain their
conditional product law. We make this observation before imposing a win.

Let \(X_\ell\) depend on the question record and the visible replies
at position \(\ell\). Suppose that for every fixed visible question
and reply it is centered over the hidden questions and has conditional
range of length at most \(w\). For every real \(t\),
\[
  \E\exp\Big(t\sum_{\ell=1}^n X_\ell\Big)\le e^{nt^2w^2/8},\qquad
  \Pr\Big\{\sum_{\ell=1}^n X_\ell\ge nh\Big\}
      \le e^{-2nh^2/w^2}\quad(h,w>0).
\]
Indeed, condition on the visible words. The second derivative of
each log moment generating function is a tilted variance at most
\(w^2/4\). Integrate twice, multiply the conditional bounds and
optimize in \(t\). The lower tail follows by changing signs.

The second fact compares different word lengths. Fixing the questions
outside a set of coordinates and summing over the unused answers gives
a word strategy on that set. In particular
\(p_{n+1}\le p_n\). Conversely, tensoring independent strategies
arbitrarily close to optimal gives \(p_{kn}\ge p_n^k\).
If \(p_n\le C e^{-cn}\) holds at every length for fixed \(C,c>0\),
taking \(k\)-th roots at length \(kn\) and letting \(k\) grow gives
\(p_n\le e^{-cn}\).

\section{Copying a player group with word constraints}\label{sec:copy}
We can sample a second question for a player, but the two measurements
it would take to answer both questions need not commute. Instead we
put a second group of players in the commutant of the first. This gives
the collision inequality of Gu~\cite[Lemma 4]{Gu} in a form that lets
us keep an event on a whole word when we square its probability.

We single out one player with question and reply \(x,a\). The record
\(r\) contains all the questions, including \(x\), and all replies
except \(a\). These symbols may denote whole words. In the copied
experiment the referee draws \(x\) and then two independent question
records conditional on \(x\). The referee does not reveal \(x\) to
either group. Each remaining player sees only their own question.
We write \(r,r'\) for the two records after the players reply.

\begin{lemma}[Forced replies]\label{lem:forced}
Suppose a Boolean event \(F(x,a,r)\) has at most one legal
\(a\) for each \(r\). Write \(DF\) for the event that both records
admit a legal answer and the two required answers coincide. Then
\[
    \big(\Pr(F)\big)^2\le\sup_{\mathrm{copied}}\Pr(DF).
 \tag{3}\label{eq:3}
\]
\end{lemma}
A restriction on the word of a retained site can be included in
\(F\). It then holds separately on each of its two descendants.
Their answers need not be independent.

\begin{proof}
Let \(M\) be the von Neumann algebra generated by the remaining
players. To realize the second group in its commutant we first
arrange, up to an arbitrarily small error, that the vector \(\Omega\)
is cyclic and separating for \(M\) and that the omitted player's
POVMs lie in \(M'\). The closed span of all words in the finitely
many effects applied to the original vector is separable and reduces
every effect. On a countable direct sum of copies of this space the
operators act diagonally. We give the original vector squared weight
\(1-\epsilon\) in the first slot and distribute the remaining weight
over a dense sequence of unit vectors, with positive weight in each
slot. The resulting vector separates the diagonal algebra. To make
it cyclic we restrict to its closed orbit under that algebra. This
subspace reduces the algebra, so the retained effects restrict and
the omitted player's POVMs compress to POVMs in the commutant.
Restriction is faithful, and the new unit ball is the weak-operator
continuous image of the original compact unit ball. Thus the restricted
algebra is again a von Neumann algebra. Event probabilities change by
at most \(\epsilon\), and bounded scores converge as well.

By Appendix~\ref{sec:modular} there is an antiunitary involution
\(\mathcal J\) fixing \(\Omega\) with \(\mathcal J M\mathcal J=M'\).
The map \(T\mapsto\bar T=\mathcal J T\mathcal J\) is conjugate linear
and preserves products and adjoints. Since the modular polar decomposition
gives \(S^*\Omega=\mathcal J\Delta^{1/2}S\Omega\) for \(S\in M\),
the form
\[
 b(S,T)=\langle\Omega,S\bar T\Omega\rangle
       =\langle T\Omega,\Delta^{1/2}S\Omega\rangle
\]
is positive semidefinite, since \(b(S,S)=\|\Delta^{1/4}S\Omega\|^2\). For positive
\(S,T\) its entries are nonnegative because \(S\) commutes with
\(\bar T\).

At fixed \(x\), write the omitted player's effects as \(\bar h_a\)
and the other players' product effects as \(E_r\). In a sum over
\(r\), average the questions with their conditional law and sum over
replies. Put \(T_a=\sum_r F(x,a,r)E_r\) with this convention.
Cauchy--Schwarz bounds the square of the conditional success by
\[
 \Pr(F\mid x)^2
 =\Big|\sum_a b(T_a,h_a)\Big|^2
 \le\Big(\sum_a b(T_a,T_a)\Big)\Big(\sum_d b(h_d,h_d)\Big)
 \le \sum_a b(T_a,T_a),
\]
since \(\sum_{a,d}b(h_a,h_d)=1\) and each summand is nonnegative.
The last expression pairs the retained sites with their conjugates,
which commute with the original group. Its coefficient counts common
legal answers and so equals the indicator of \(DF\). Jensen's inequality
in \(x\), followed by passage to the limit, gives \eqref{eq:3}.
\end{proof}

When uniqueness fails, counting all common answers can give a score
larger than one. We can instead weight the retained records by
vectors. This lets us control the cost of eliminating a player by
a norm bound, even when both replies are legal.

\begin{lemma}[Vector scores]\label{lem:vector}
Give real vectors \(U_{x,a},V_r\)
in a finite Euclidean space with \(\|U_{x,a}\|\le1\). Put
\(H=U_{x,a}\cdot V_r,\ K=V_r\cdot V_{r'}\). For coordinatewise scores
on a word experiment,
\[
  \left(\E\prod_{\ell=1}^n H_\ell\right)^2
       \le\sup_{\mathrm{copied}}\E\prod_{\ell=1}^n K_\ell . \tag{4}\label{eq:4}
\]
\end{lemma}
\begin{proof}
The product of the scores is itself an inner product of tensor products
over positions. For component \(j\) of these tensors we replace \(T_a,h_a\)
in the preceding Cauchy--Schwarz bound by
\(\sum_r V_r(j)E_r,\ \sum_a U_{x,a}(j)h_a\), respectively. Since the
omitted side still has norm at most one, the second factor is
\(\sum_{a,d}(U_{x,a}\cdot U_{x,d})b(h_a,h_d)\le1\).
The first gives the claimed product of \(K\)'s after averaging over
the hidden word and applying Jensen's inequality.
\end{proof}
We will use \eqref{eq:4} only with positive scalar scores.

\section{A bias that cannot survive copying}\label{sec:bias}
The proof of \eqref{eq:1} uses a symmetry that survives each elimination.
Writing \(s=(-1)^a\) and flipping Charlie's answer at input one, we
can express the ordinary parity test on the even plane as
\[
    \prod_{j=1}^m s_j=(-1)^{|q|/2},\quad |q|=\sum_j q_j,
    \qquad q\text{ uniform of even weight}. \tag{5}\label{eq:5}
\]
Initially \(m=3\), since \(xy+z=|q|/2\bmod 2\) on the original
support. The extra condition of \(J\) is unchanged at \(000\).

\subsection{Selecting a player before copying}\label{sec:select}

Write \(W\) for winning \(J\) everywhere and \(N\) for the number of
\(000\)'s. To separate a local bias from sampling error we put
\[
 Z_j=-\sum_\ell \ind_{q_{j,\ell}=0}s_{j,\ell},\qquad
 T_j=\sum_\ell(2\ind_{q_\ell=000}-\ind_{q_{j,\ell}=0})s_{j,\ell}.
\]
On \(W\), exactly two signs are negative at every \(000\), so
\(\sum_j Z_j=2N+\sum_j T_j\). Given player \(j\)'s words the
summands in \(T_j\) are centered in \([-1,1]\). Except on an event
of probability at most \(4e^{-n/6272}\),
\(N\ge (1/4-1/112)n\) and \(T_j\ge -n/56\) for all three sites,
by Section~\ref{sec:words}. It follows that
\[
 \Pr(W)\le 4 e^{-n/6272}
       +\sum_{j=1}^3\Pr\{W,\ Z_j\ge n/7\}. \tag{6}\label{eq:6}
\]
Indeed, on the good event and \(W\), \(\sum_j Z_j\ge3n/7\).
The sum on the right runs over fixed choices of a marked player.
Each term is a joint probability, not a probability conditioned on winning.

\subsection{Preservation of the parity law}\label{sec:preserve}

Copying preserves \eqref{eq:5} up to local flips. After one elimination,
the two strings \(u,v\) of length \(m-1\) both have parity \(x\), the
hidden bit. Their concatenation is uniform on the even plane of length \(2m-2\):
each even tuple determines the hidden bit and occurs with probability
\(2^{-1}2^{-2(m-2)}\).
Different positions remain independent. The omitted sign
is forced by each record. The equality of its two predictions
requires product sign \((-1)^{(|u|+|v|)/2+x}\) on the retained
answers. Flip each sign of the second group at local input one.
Their product is multiplied by \((-1)^x\), giving precisely \eqref{eq:5}
at size \(2m-2\). Other winning conditions are evaluated by undoing
these local flips and reconstructing the hidden bit and reply.
The extra restrictions preserve uniqueness. The statistic
\(Z_j\) only uses the zero setting and is unchanged by the flips.

For a summand of \eqref{eq:6} we mark player \(j\). We eliminate only unmarked
players, marking both descendants of each marked site. After \(d\) steps
there are \(2^d\) marked and two unmarked sites. By \eqref{eq:3} the original
event probability to the power \(2^d\) is at most the supremal
probability of \eqref{eq:5} everywhere with \(Z_i\ge n/7\) at every marked
site. For this bound we can discard the exclusion of \(000\) as soon
as we have imposed the word restriction in \eqref{eq:6}.

\subsection{A second moment over the marked sites}\label{sec:moment}
At \(d=6\) the bias outweighs the diagonal. Summing only over the \(M=64\)
marked sites at a single position, we have
\[
  L_b=\sum_{i:\ q_i=b}s_i,\qquad
  L_0^2+L_1^2=M+2\sum_{i<j}\ind_{q_i=q_j}s_i s_j .
\]
For a fixed marked pair \(i,j\), write \(R\) for all other sites.
On a parity win its term in this last sum is
\[
 Y_{ij}=\ind_{\{|q_R|\text{ even}\}}
      (-1)^{\lfloor |q_R|/2\rfloor+q_i}\prod_{k\in R}s_k . \tag{7}\label{eq:7}
\]
The replacement is valid on a win, but we estimate it in the copied
experiment before imposing a win. Given the complete words of \(R\),
wherever \(|q_R|\) is even the missing pair is equally likely to be
\(00\) or \(11\), independently across positions. These give opposite signs in \eqref{eq:7}.

On the copied event, \(\sum_\ell L_{0,\ell}\le -Mn/7\).
Cauchy--Schwarz forces the sum of the two squares over positions
to be at least \(nM^2/49\). Thus some pair has mean \(Y_{ij}\)
at least
\[
    \delta=\frac{M^2/49-M}{M(M-1)}=\frac5{1029}.
\]
By the conditional concentration estimate and a union bound, the
copied event has probability at most
\(\binom{64}{2}e^{-n\delta^2/2}\). Taking the \(64\)th root in
each summand of \eqref{eq:6} gives
\[
 p_n(J)\le 4e^{-n/6272}
    +3\binom{64}{2}^{1/64}e^{-n\delta^2/128}.
\]
Since \(\delta^2/128<1/6272\), tensoring removes the constant
prefactor. This proves \eqref{eq:1}.

\section{Two eliminations and a sharp six-site inequality}\label{sec:six}

If we keep the exclusion as well as the bias in \eqref{eq:6}, two
eliminations suffice. By the symmetry of \eqref{eq:5} we may call the
marked player \(C\). Eliminating \(A\) leaves the sites in the order
\(B,C,B',C'\). Eliminating the first \(B\) then leaves two groups,
ordered as follows:
\[
    (C,B',C')\quad (C,B',C').
\]
Call the first position in each group its distinguished site. Each
has \(Z\ge n/7\). The other two descendants of \(C\) also satisfy
the restriction, which we may drop at those two sites.
Let \(G_6\) be the resulting single-coordinate test,
normalized by Section~\ref{sec:preserve} at each step. The two other sites in each
group are called paired sites.

It is convenient to describe \(G_6\) recursively, starting from the
symmetric test \eqref{eq:5} with the exclusion at \(000\). At each step the
two groups must have the same input parity. The referee undoes the
input-one flips in the second group and prepends the common parity
bit to both inputs. The test passes if a single choice of prepended
reply makes both parent tests pass. This description exhibits the
following symmetries.

\begin{itemize}
\item Interchange the two groups or independently exchange the paired
  sites in either group.
\item Add the entire input tuple to the reply tuple modulo two.
\end{itemize}

For the last operation the parent test is invariant by induction,
since the two prepended replies both change by the hidden bit.
Exchanging the groups amounts, after undoing flips, to an exchange
and this same change in both parent tests. Exchange of the two paired
sites uses the symmetry of the second pair at size four. All these
permutations preserve the set of distinguished sites.

\subsection{The consistent one-coordinate laws}\label{sec:consistent}

We first ask what the marginal constraints alone imply at one position.
A law giving an answer distribution at each supported input is \emph{consistent}
if every subset marginal depends only on the inputs in that subset.

\begin{proposition}\label{prop:six}
Suppose a consistent law wins \(G_6\) perfectly. Average
the law over the operations above. Let \(s\) be the mean sign at
zero for a distinguished site, averaged over the two such sites.
Then
\[
    s\ge -1/5 . \tag{8}\label{eq:8}
\]
The bound is sharp.
\end{proposition}
\begin{proof}
It suffices to know the moments at a single input. For \(D\subseteq[6]\)
let \(m_D\) be the sign-product moment at input \(0^6\) on the sites in
\(D\), averaged over the site permutations. Parity gives
\(m_D=m_{D^c}\) and \(m_\varnothing=1\). At general even input \(q\)
the moment vanishes for odd \(|q_D|\), by the input-addition
symmetry. For even \(|q_D|\) the moment is
\((-1)^{|q_D|/2}m_D\). Indeed, \eqref{eq:5} expresses it through the complement,
where consistency lets us change \(q_D\) to zero with \(q_{D^c}\) fixed.
Returning to the original subset then lets us change \(q_{D^c}\) to zero.

To collect equal moments we count distinguished and paired sites in
each group. Sorting and concatenating the two pairs of counts gives
a code. The lexicographically smaller of the codes for a subset and
its complement takes one of the following twelve values:
\[
\begin{gathered}
 0000,\quad 0001,\quad 0002,\quad 0010,\quad 0011,\quad 0012,\\
 0101,\quad 0102,\quad 0110,\quad 0111,\quad 0202,\quad 0210 .
\end{gathered}
\]
For a parity-correct cell \((q,a)\) write
\[
 R(q,a)=\tfrac12\sum_{D:\ |q_D|\ {\mathrm{even}}}
    (-1)^{|q_D|/2+\sum_{i\in D}a_i} m_D .
\]
Expanding the six answer indicators shows that \(R\) is \(32\)
times the cell probability. It is zero for a forbidden cell.
In the following linear combination all negative weights therefore
multiply zeros.
\begin{center}
\begin{tabular}{@{}ccrc@{\qquad\quad}ccrc@{}}
\toprule
\(q\)&\(a\)&Weight&Legal&\(q\)&\(a\)&Weight&Legal\\
\midrule
000011&000001&5&no  &000000&001100&\(-1\)&no\\
001111&000000&1&yes &000011&100101&\(-4\)&no\\
001111&010111&1&yes &000011&101001&\(-2\)&no\\
100111&011000&2&yes &100100&000001&\(-4\)&no\\
101101&000000&8&yes &100111&000000&\(-2\)&no\\
\bottomrule
\end{tabular}
\end{center}
Summing over the \(64\) subsets gives the coefficient vector
\((4,0,0,20,0,0,0,0,0,0,0,0)\). Code \(0010\) represents a single
distinguished site. Thus \(4m_\varnothing+20s\ge0\), proving \eqref{eq:8}.

For equality, take the moments in code order to be
\[
      \tfrac15(5,-2,-1,-1,2,-3,1,0,0,-1,1,1).
\]
Assign mass \(R(q,a)/32\) on parity-correct cells and zero elsewhere.
The finite calculation in \texttt{six\_site} checks that these
probabilities are nonnegative multiples of \(1/40\), sum to one
on each row, vanish off \(G_6\), and give the same marginal on every
subset for all inputs agreeing there. Both distinguished means are
\(-1/5\).
\end{proof}

\subsection{Applying the inequality to words}\label{sec:empirical}

A winning word need not have a consistent empirical table. We can,
however, bound the discrepancies before imposing a win and then
ask how much error the ten-term inequality tolerates.

Let \(\widehat m_D(q)\) be \(32/n\) times the sum of the sign
product on \(D\) over positions of input \(q\). For any two
supported inputs agreeing on \(D\), the difference of these empirical
moments has centered summands before division by \(n\), with range
of length at most 64. This follows by conditioning on all words
in \(D\). Write \(\lambda=1/2048\). Except on a set of probability
at most \(2\cdot64\cdot32^2\exp(-n\lambda^2/2048)\), all such
differences are at most \(\lambda\) in absolute value. This includes
\(D=\varnothing\). Average the empirical tables by the symmetries
above, permuting whole sites and applying the input-addition operation
at all sites. The bounds persist since the sign multipliers for
compared inputs agree on \(D\).

On a full win use these symmetrized moments at zero for \(m_D\).
The complement identity there is exact and \(m_\varnothing\le1+\lambda\)
by averaging over all inputs. The moment formula at even \(|q_D|\)
now costs at most \(2\lambda\), once for each change of input. The
odd moments still vanish exactly. Each \(R\) in the table is within
\(64\lambda\) of 32 times the corresponding cell entry of the
symmetrized table of counts scaled by \(32/n\). Forbidden cells have
mass zero. The absolute multipliers sum to 30, so
\[
    4(1+\lambda)+20s\ge-1920\lambda .
\]
For a distinguished site, averaging its empirical moment over the
16 inputs with its letter zero gives at most \(-2/7\) by the two
word restrictions. This average differs from its zero-row moment
by at most \(\lambda\). Hence \(s\le-2/7+\lambda\), contradicting
the displayed inequality. The exceptional probability therefore
bounds the copied event. Taking fourth roots and using \eqref{eq:6} gives
exponential decay after two eliminations. The equality case of
Proposition~\ref{prop:six} explains why the restriction must travel with
the marked player: consistency alone allows a perfect six-site law.

\section{From finite score inequalities to exponential decay}\label{sec:weighted}

When both replies of the omitted player are legal, the number of
common replies can exceed one. We use \eqref{eq:4} with positive scores
close to one. The gap on legal cells appears to first order, whereas
averaging the centered terms costs only a quadratic error.

All games in this section have the uniform even input law. At a cut
\(j\), \(r\) includes the context and the two replies after deleting
site \(j\). The copied law has eight equiprobable ordered context
pairs. Subscript 0 denotes the original experiment and \(j=1,2,3\)
indexes the copied experiments by cut.

A \emph{centered test} may use the full question record but only the
replies of some subset of sites. Its mean over the hidden questions
must vanish for every fixed visible question and reply. The empty
subset is allowed. For a sum \(L_i\) of centered tests let
\(\Lambda_i\) be the sum of their range lengths. For terms of positive
range \(w_j\), apply H\"older's inequality with exponents
\(\Lambda_i/w_j\) and use Section~\ref{sec:words} to obtain
\[
 \E\exp(t\textstyle\sum_\ell L_{i,\ell})
    \le\exp(nt^2\Lambda_i^2/8). \tag{9}\label{eq:9}
\]
Terms of zero range vanish. The subsets in this estimate can differ.

\begin{lemma}[Finite criterion]\label{lem:criterion}
For each cut use real vectors \(u_{x,a},v_r\) of norm at most one
and numbers \(|h_r|\le1\), where \(x,a\) are the omitted letter
and answer. Write
\[
 A_j=h_r+u_{x,a}\cdot v_r-\tfrac12\|u_{x,a}\|^2,\qquad
 B_j=h_r+h_{r'}+v_r\cdot v_{r'} .
\]
Suppose for \(g>0\) we have pointwise
\[
\begin{aligned}
 2\sum_j A_j&\ge g+L_0 &&\text{on every legal original cell},\\
 B_j&\le L_j &&\text{on every copied cell at cut }j .
\end{aligned} \tag{10}\label{eq:10}
\]
Put \(C=150+\sum_{i=0}^3\Lambda_i^2\),
\(t=\min(1/16,g/(2C))\). Then
\[
    p_n\le e^{-ntg/14}. \tag{11}\label{eq:11}
\]
\end{lemma}
\begin{proof}
To realize both first-order terms with the same vectors, we set in \eqref{eq:4}
\[
 U=(\sqrt{1-t\|u\|^2},\sqrt t\,u),\qquad
 V=(1+t h,\sqrt t\,v).
\]
The leading coordinate gives both scores a positive lower bound. We have
\(\log H\ge t A_j-20t^2,\ \log K\le t B_j+t^2\).
Indeed \(|H-1|\le3t\), the square root differs from
\(1-t\|u\|^2/2\) by at most \(t^2\) by rationalization, and
\(\log(1+w)\ge w-w^2\) for \(|w|\le1/2\).
The upper bound follows from \(\log K\le K-1\).

Fix an original strategy and suppose that the full-win event \(W\)
has positive probability \(p\). Positivity lets us restrict the left
expectation in \eqref{eq:4} to \(W\) for each cut. Each square contributes
twice the log of the event probability. By Jensen the three logs total at least
\[
  6\log p+ntg+t\E[\textstyle\sum_\ell L_{0,\ell}\mid W]-120nt^2.
\]
By \eqref{eq:9} at \(-t\) and Jensen on the event, the conditional expectation
multiplied by \(t\) is at least \(\log p-nt^2\Lambda_0^2/8\).
The logarithms on the right sum to at most \(nt^2(3+\sum_{j=1}^3\Lambda_j^2/8)\)
by \eqref{eq:9} and \eqref{eq:10}. Hence \(7\log p\le-ntg+nCt^2\le-ntg/2\).
\end{proof}

\section{Classification of the maximal tables}\label{sec:tables}
The criterion leaves a finite problem. We first reduce the list of tables.
\subsection{Enumeration}\label{sec:enumerate}
Deleting cells can only lower the value. It therefore suffices to study
maximal tables without a deterministic solution. We can recognize these
tables by a condition on the edges of a graph.
The four questions, or contexts, are indexed in the order \(000,011,101,110\)
starting at zero. Each local letter occurs in exactly two contexts, so
the six letters are the edges of the complete graph on the contexts.
Player \(j=1,2,3\) has the matching joining \(q\) to \(q\oplus j\), with
bitwise XOR on the indices. Thus a deterministic strategy is just a bit
assignment on the six edges. At each vertex we read the three incident
bits in increasing order of the opposite vertex, first bit least
significant. An 8-bit row mask has bit \(i\) set precisely when pattern
\(i\) is legal.

An empty row gives \(p_n\le(3/4)^n\). Otherwise a table with no
deterministic solution can be enlarged to an inclusion-maximal such
table with all rows nonempty. Vertex permutations preserve the three
matchings as a set and only relabel players and letters. An independent
bit flip at each edge relabels the answer at one local letter. These
\(24\cdot64\) operations preserve the uniform repeated values.

The search uses bit sets of the 64 assignments. By symmetry a smallest
row can come first, with its mask minimal under permutations fixing
that vertex and under edge flips. Its size is at most six: four rows
of size at least seven exclude at most \(4\cdot8\) assignments.
The search ranges over ordered pairs of second and third rows no smaller
than the first. Maximality then determines the last row. Indeed, if
\(S\) consists of the assignments surviving the first three rows and
\(\pi_3\) reads the bits at vertex \(3\), the last row must be
\(\{0,1\}^3\setminus\pi_3(S)\). A projected pattern would solve the table;
any other pattern can be added without solving it.
The verifier checks this complement condition at every vertex and the
size condition on the last row, counting each orbit only once. For each
representative, \texttt{verify.py} also tests the \(64\) assignments directly
and finds, for every missing cell, an assignment failing only there.
The resulting partition is as follows.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Class & Orbits & Tables\\
\midrule
Integer inequalities of Section~\ref{sec:certs} & 71 & \(41{,}252\)\\
\((60,60,105,150)\) & 1 & \(48\)\\
\((105,105,105,150)\) & 1 & \(8\)\\
\((6,105,105,235)\) & 1 & \(192\)\\
\midrule
Total & 74 & \(41{,}500\)\\
\bottomrule
\end{tabular}
\end{center}
The full XOR rows have masks \(105\) and \(150\).
An odd number of odd-parity rows is inconsistent, giving exactly
eight such tables. Every even pattern of row parities is solvable
by pairing up its odd vertices and setting the corresponding edges
to one. This accounts for all XOR cases in the count.

\subsection{Integer inequalities for 71 orbits}\label{sec:certs}

For most orbits it suffices to combine a few types of linear forms
so that every original column has a strictly negative coefficient
and no copied column has a positive one. The keys of \texttt{CERTS} in
\texttt{verify.py} are the least tables in lexicographic order in these
\(71\) orbits. Each legal cell has an indeterminate \(p_q(a)\), where
\(a\) now denotes a triple. At cut \(j\), \(b=a^-\) denotes the remaining
pair in player order and \(p_q^-(b)\) the marginal sum. For contexts
sharing the omitted letter we introduce symmetric indeterminates
\(t^j_{ql}(b,c)=t^j_{lq}(c,b)\), initially keeping only labels in the
projections of the respective legal rows.

We form linear differences of the following pairs of expressions,
taking the left expression with positive sign. These are formal
rows for a coefficient calculation. We will not need empirical
frequencies to satisfy the equalities exactly. The row and block
indices in the verifier start at zero.
\begin{enumerate}
\item Compare the row mass at \(q\) with the mass at zero, for \(q=1,2,3\).
\item For each cut in player order, visit \(q=0,1,2,3\), putting
   \(r=q\oplus j\). If \(q<r\), compare masses with the omitted
   answer bit equal to one at \(q,r\), and create the block for this
   pair. For every \(q\), regardless of its order relative to \(r\),
   take \(l=q,r\) in that order and each projected label \(b\) at
   \(q\) in lexicographic order. The corresponding equality is
   \(\sum_c t^j_{ql}(b,c)=p_q^-(b)\).
\item At the end of each cut, choose one of the retained sites in the
   first group and one in the second, and fix their two question
   bits, all choices in lexicographic order. Compare the masses with
   both answers one at the two compatible records. Give the positive
   sign to the record where the unselected question in the first
   group is zero. There are exactly two records since the four
   questions have even parity.
\end{enumerate}

Each block with \(D=\{q,r\}\) uses the two entries \(u_0,u_1\)
followed by \(v_{lb}\) in context and projected-label order. For
this integer vector \(w\) the additional form is
\[
 \sum_{l\in D,a}p_l(a)(2u_{a_j}^2-4u_{a_j}v_{l,a^-})
  +\sum_{l,k\in D,b,c}t^j_{lk}(b,c)v_{lb}v_{kc}. \tag{12}\label{eq:12}
\]
In each certificate the first list gives equality row indices and
signed integer multipliers \(y_e\). The second list gives block
indices, positive integer multipliers \(m\) and vectors \(w\) for
\eqref{eq:12}. After adding the indicated rows, the verifier checks that
every coefficient of \(p\) is at most \(-1\) and every coefficient
of \(t\) is nonpositive. It also checks
\[
    \sum_e |y_e|+\sum m\|w\|_\infty^2\le M=400{,}000 . \tag{13}\label{eq:13}
\]
The largest cost is \(359{,}648\). Linear optimization with additional
directions from negative eigenvalues was used to find the multipliers.
Checking the resulting inequalities requires only integer arithmetic.

\subsection{Interpreting the coefficients on words}\label{sec:interpret}
The original score only needs a lower bound on legal cells. In contrast,
the copied score in \eqref{eq:4} must allow arbitrary replies, even labels
missing from the projected legal rows. We therefore extend the equality
rows to all projected labels and set \(v=0\)
on previously missing labels. Any new \(t\) column has coefficient
at most \(2M\) since an unordered variable has at most two ordered
occurrences in each test. For every missing first label and compatible
ordered context pair add the marginal equation
\(\sum_c t^j_{ql}(b,c)=0\) with multiplier \(-2M\). By symmetry
this covers every new column. There are at most \(3\cdot8\cdot4=96\)
such equations, giving the enlarged bound \(193M<10^8\) in \eqref{eq:13}.

Substitute \(p_q(a)=4P(q,a)\) and
\(t^j_{ql}(b,c)=8Q_j(q,l,b,c)\), with \(P\) an arbitrary distribution
on legal cells and \(Q_j\) an arbitrary symmetric distribution on
copied cells. No question marginal assumption is needed. Row
comparisons, local bit comparisons and the last cross comparisons
are expectations of centered tests, by their two equiprobable
records given the indicated visible questions (or the equal
unconditional record weights). A marginal equation becomes
\[
  \E_{Q_j}[8\ind_{q,l,b}-4\ind_{q,b}]
    +4\big(Q_j^{(1)}(q,b)-P^-(q,b)\big).
\]
Here \(Q_j^{(1)}\) is the first group's marginal, and \(P^-\)
forgets the omitted player's answer. Centering always
refers to the original or copied \emph{question law}, independently
of the auxiliary distributions \(P,Q_j\). For example, in the copied
experiment the first group's questions determine \(q\), and each
compatible second context \(l\) then has probability \(1/2\).
Thus the first bracket is a centered test given the first group's
questions and replies. Average each copied test with its swap. Symmetrization
preserves the bound on the sum of ranges by splitting a test into
two half-weight tests.

In each cut concatenate the vectors in \eqref{eq:12} multiplied by
\(\sqrt{8m}\), extending by zero off their block. Set \(h_{qb}\)
equal to twice the sum of multipliers of the marginal equations
at \(q,b\) in that cut. The combined expression is now
\[
   -2\E_P\sum_j A_j+\sum_j\E_{Q_j}B_j
    +\E_P L_0-\sum_j\E_{Q_j}L_j ,
\]
with the centered terms collected with the indicated signs.
For example, the \(p\) part of a block contributes
\(8m u^2-16muv\) under \(P\), and its \(t\) part contributes
\(8mvv'\) under \(Q_j\). A marginal multiplier \(y_e\) contributes
\(-4y_e\) on the corresponding original label and an average of
the two copied contributions \(4y_e\) under the swap. This is
exactly the contribution of \(h\) to \(-2A_j\) and \(B_j\).
The disjoint \(p\) and \(t\) columns give separate bounds: the original
part is at most \(-4\sum_{q,a}P(q,a)=-4\), and each copied part is
nonpositive. Point masses now suffice. On the copied side a point mass
averaged with its swap gives the same score, so \eqref{eq:10} holds with gap \(4\).
Before rescaling, squared vector norms are bounded by \(8\cdot10^8\), scalar
magnitudes by \(2\cdot10^8\), and the sum of ranges by \(16\cdot10^8\), since
each unweighted centered test has range length at most \(16\). Dividing scores
and centered terms by \(10^{10}\), hence vectors by \(10^5\), gives the unit bounds,
\(g=4\cdot10^{-10}\), \(C\le151\). Formula \eqref{eq:11} gives rate at least
\(g^2/(302\cdot14)>10^{-23}\). This proves \eqref{eq:2} for these 71
orbits and their subtables.

\section{The three remaining orbits}\label{sec:forms}

Two orbits reduce to the puncture, one directly and one by random restriction.
The perfect orbit lies between them in the list from Section~\ref{sec:tables}:
\[
 (60,60,105,150),\qquad(105,105,105,150),\qquad(6,105,105,235).
\]

\paragraph{A local change of reply.}
Table \(H\) asks for \(b+c=1\) when \(x=0\) and
\(a+b+c=y\) when \(x=1\), in bits. At zero Alice's bit is ignored,
so she may replace it by 1. This turns every \(H\) win into a \(J\) win,
giving \(p_n(H)\le p_n(J)\).

\paragraph{The full XOR orbit.}
The second table is the perfect GHZ game. On the state
\((|000\rangle+|111\rangle)/\sqrt2\) the players measure the Pauli
operators \(X,Y\) at \(0,1\), negating Charlie's result at one. The
operators \(X,Y\) flip all three bits with the required product sign
since \(Y|0\rangle=i|1\rangle,\ Y|1\rangle=-i|0\rangle\).
For a proper subtable we can translate the question of a missing legal
cell to zero by an even tuple. The parity signs then differ from the
required ones on an even set of vertices. Pairing these vertices and
flipping the edges between partners restores the signs. Flipping the
edges of a triangle preserves the signs and lets us flip any two edges
at zero. We can therefore send the missing reply to \(000\), leaving a
subtable of \(J\).

\paragraph{A random restriction.}
At \(000\) this table requires both \(c=0\) and \(a+b=1\).
The middle two rows require even answer parity, and at \(110\)
one needs \(c=1\) or \(a=b\). Let \(M_0\) count positions with \(z=0,c=1\).
On a full win \(W\) each such position must be in the last row.
Given Charlie's entire transcript, the chance that every one of
these positions lies in that row is \(2^{-M_0}\), by conditional
independence. Thus \(\E[\ind_W 2^{M_0}]\le1\).
The reciprocal weight has a different interpretation. Outside those
positions the four tests show that a win implies a win in \(H\) on
\((z,x,y)\) with replies \((c,a+x,b)\). If each position is selected
independently with probability \(1/2\), then on \(W\) the chance of
avoiding the exceptions is \(2^{-M_0}\). Fixing unselected questions
and summing out unused answers leaves a strategy on the selected
coordinates. Thus \(\E[\ind_W 2^{-M_0}]\le\E p_K(H)\) for
\(K\sim\Bin(n,1/2)\). Cauchy--Schwarz combines the two weights:
  \[
      \Pr(W)\le\left(\frac{1+e^{-\gamma}}2\right)^{n/2}
    \le e^{-\gamma n/8}.
  \]
  We used \(1-e^{-\gamma}\ge\gamma/2\) for \(0\le\gamma\le1\).

\paragraph{Conclusion for Boolean tables.}
A deterministic solution gives value one, as does any relabeling of
the full GHZ table. Conversely, a table without a deterministic solution
either has an empty row or lies in one of the maximal tables just
classified. Even in the perfect orbit every proper subtable is covered
by a puncture. Hence in every nonperfect case we obtain \eqref{eq:2},
since \(\gamma/8>10^{-23}\).

\paragraph{Positive reweightings and probabilistic tests.}
For a fully supported law \(\mu\) and acceptance probabilities
\(V(q,a)\) let \(B=\ind_{V=1}\) and \(d=4\min_q\mu(q)\).
If the uniform Boolean game is perfect, the preceding explicit
perfect strategies work for \(V\). Otherwise set
\(\eta=\min_{V<1}(1-V)>0\). At each coordinate use a uniform
question and test \(B\) with probability \(d\eta\). With remaining
probability use the residual question law restoring \(\mu\) and
accept automatically. If \(d\eta=1\) no residual draw is needed.
Given \(q\), the probability of testing \(B\) is
\(d\eta/(4\mu(q))\le\eta\), so after averaging the hidden flags
the new verifier dominates \(V\) pointwise. Fixing the flags and
all unused questions reduces the problem to a uniform Boolean
game on a binomial number of selected coordinates. With
\(b=\exp(-10^{-23})\) the result is
\[
    p_n(V,\mu)\le[1-d\eta(1-b)]^n . \tag{14}\label{eq:14}
\]
This finishes the proof of Theorem~\ref{thm:main}.

\section{A one-copy bound for the puncture}\label{sec:one}

The repetition proof detects a bias on long words. At one copy we
can instead compare this bias with the near anticommutation forced
by a small loss in the parity test.

\begin{proposition}
The game \(J\) satisfies \(15/16\le p_1(J)\le1-1/1600\).
\end{proposition}
\begin{proof}
In the full GHZ strategy of Section~\ref{sec:forms}, a product over any
nonempty proper subset of sites flips just those qubits. Its expectation
therefore vanishes. Since parity is fixed, the four parity-correct
replies are equiprobable. Deleting one of them at one question costs
\(1/16\).

For the converse we work with reflections \(A_x,B_y,C_z\) in the symmetric
convention and put \(R_q=(-1)^{|q|/2}A_{q_A}B_{q_B}C_{q_C}\). A
self-adjoint binary POVM difference \(T\) is the compression of
the reflection with rows \((T,\sqrt{I-T^2})\),
\((\sqrt{I-T^2},-T)\) on a private blank qubit. The compressed
spectral projections recover the original effects. Distinct sites
still commute, by continuous functional calculus. If the average
loss in \(J\) is \(p\), then
\(\|(R_q-I)\psi\|\le4\sqrt p\) at every question, since the
squared norm is four times the conditional parity loss and each
question has mass \(1/4\). Each two-factor product moves the vector
by at most \(8\sqrt p\). The difference
\(R_{000}R_{101}-R_{110}R_{011}\) is
\(-\{A_0,A_1\}C_0C_1\). Thus
\(\|\{A_0,A_1\}\psi\|\le16\sqrt p\) by commutation and unitarity.
The other sites follow by symmetry. Conjugation of \(A_0\) by
\(R_{101}\) changes its mean by at most \(8\sqrt p\), whereas the
conjugate \(A_1A_0A_1\) acts within \(16\sqrt p\) of \(-A_0\) on
the vector. Every zero-setting mean therefore has magnitude at most
\(12\sqrt p\). At \(000\) the sum of signs is \(-1\) on a win and
at most \(3\) on a loss, whose conditional probability is at most
\(4p\). Thus \(-36\sqrt p\le -1+16p\), or
\(1\le36\sqrt p+16p\). This fails for \(p\le1/1600\).
\end{proof}
For comparison, the exact classical values at lengths one and two
are \(3/4\) and \(5/8\), respectively. For each pair of deterministic
answer functions for Alice and Bob, the procedure \texttt{classical\_J}
chooses Charlie's best reply separately at each of his input words
and then maximizes over the first two functions.

\newpage
\section{Punctured GHZ tests with more players}\label{sec:many}

With more players the bias forced by a deletion may be visible only
in a product of signs. The parity rule identifies the product on a
block with that on its complement at zero input. This lets us mark
the smaller block and leave two outside sites available for copying.

\begin{theorem}[Single-cell punctures]\label{thm:many}
For each fixed \(k\ge3\), take the uniform even-weight questions and
the parity rule \eqref{eq:5} on \(k\) sites. Removing any one legal cell,
or any nonempty set of legal cells, gives exponential decay under
unrestricted commuting-operator strategies. The conclusion extends
to positive reweightings and probabilistic verifiers whose perfect
cells lie in such a deletion.
\end{theorem}

\begin{proof}
By monotonicity it suffices to delete one cell. For a deletion at
\((q^*,a^*)\) we write the old input as \(q\oplus q^*\) and the old answer as
\(a_i\oplus a_i^*\oplus q_i q_i^*\) at site \(i\). The identity
\(|q\oplus q^*|/2=|q|/2+|q^*|/2-\sum_i q_iq_i^*\) restores \eqref{eq:5}
and places the omission at zero.

Put \(\alpha=2^{1-k},\ L=2^{k-1}-1,\ \beta=\alpha/(4L)\).
The first two parameters are the mass of the zero input and the number of
complementary pairs of nonempty proper subsets. In each pair we fix a member
\(D\) of size at most \(k/2\), with sign product \(s_D\). On a win at zero, \(\prod_i(1+s_i)=0\) and
\(s_D=s_{D^c}\). Expanding the product and pairing complements
gives \(2+2\sum_D s_D=0\). Except with probability
\(e^{-n\alpha^2/2}\) there are at least \(n\alpha/2\) zero inputs.
On a full win outside this exception some \(D\) satisfies
\(-\sum_\ell\ind_{q_\ell=0}s_{D,\ell}\ge n\alpha/(2L)\).
Given the words in \(D\), the conditional probability of the all-zero
question is \(c_D\ind_{q_{D,\ell}=0}\), where
\(c_D=2^{|D|+1-k}\). In particular,
\(2^{|D|+1-k}\le 1/2\), since \(|D|\le\lfloor k/2\rfloor\le k-2\).
Replacing the indicator in the last sum by this conditional mean
costs at most \(n\beta\) in the required direction, except on a set
of probability at most \(L e^{-2n\beta^2}\). Indeed, for each fixed
\(D\) the signed differences are centered with conditional range
of length at most one. Apply Section~\ref{sec:words} and take a union
bound. Since \(\alpha/(2L)=2\beta\) and \(0<c_D\le1\), some block
\(D\) satisfies
\[
    -\sum_\ell\ind_{q_{D,\ell}=0}s_{D,\ell}
    \ge n\beta .
\]

For each fixed \(D\) we bound the joint event of a full win and this
restriction. As long as we retain \(D\), we can repeat the elimination
of Section~\ref{sec:bias}: there are at least two outside sites and a step
changes their count from \(u\) to \(2(u-1)\). To dominate the diagonal
term we let \(M\) be a power of two at least \(2/\beta^2\). After \(\log_2 M\)
steps there are \(M\) disjoint retained blocks. Each inherits the restriction
because input-one flips have no effect at the all-zero block setting.
We distinguish one site in each block to play the role of a single bit.
For \(b=0,1\), sum the block sign products over blocks whose
distinguished input is \(b\) and whose other inputs are zero.
The squares of these two sums have diagonal contribution at most
\(M\). For a pair of blocks we use \eqref{eq:5} to replace the cross term
before the factor two by a centered statistic, as in \eqref{eq:7}.
Given the words of all sites except the two distinguished sites in
this pair, we can test the zero conditions on the nondistinguished
sites of both blocks. If both conditions hold and
the remaining weight is even, the unseen bits are \(00\) or \(11\)
with equal probabilities. The product of the two block signs on
a win equals the sign product \emph{outside both blocks} times the
required parity sign, which changes sign between these two choices.
The statistic defined by this replacement is centered without
conditioning on a win. In every other case the cross term is zero.

The sum of the squares over positions is at least \(nM^2\beta^2\)
by Cauchy--Schwarz. As in Section~\ref{sec:moment}, some pair has
empirical mean at least \(\delta=(M\beta^2-1)/(M-1)>0\). Accounting
for the \(M\)th root in the copying bound gives
\[
 p_n\le e^{-n\alpha^2/2}+L e^{-2n\beta^2}
     +L\binom{M}{2}^{1/M}e^{-n\delta^2/(2M)} .
\]
Tensoring removes constant factors, giving rate
\(\min(2\beta^2,\delta^2/(2M))\). For reweighting use
\(d=2^{k-1}\min_q\mu(q)\) in \eqref{eq:14} and the corresponding exponential
base.
\end{proof}

\section{The eleven-bit Hamming game}\label{sec:hamming}

On a different support the first repetitions need not lower the value
at all. Let the question be uniform on \(100,010,001\). The player who
sees one is inactive. The other two return eleven-bit strings and win
precisely at Hamming distance eight. We call this game \(D\). Indexing
questions by the inactive player, labeled \(0,1,2\), turns a sequence of
questions into a ternary word. More generally the players may answer
with vertices of a finite simple graph on a nonempty vertex set and win
on adjacent pairs. A single edge on two vertices gives the
anti-correlation game discussed in~\cite[Appendix A]{Mittal}.

\begin{theorem}[Hamming game]\label{thm:hamming}
For unrestricted commuting-operator strategies,
\[
\begin{gathered}
 p_1(D)=p_2(D)=p_3(D)=\frac23,\\
 \frac{52}{81}\le p_4(D)\le \frac23-\frac{1}{1323}
    =\frac{881}{1323}.
\end{gathered} \tag{15}\label{eq:15}
\]
The lower endpoint at four copies is the exact classical optimum.
Moreover \(p_n(D)\le1/2+O(n^{-1/4})\). Both upper bounds apply to
every triangle-free graph in place of the distance-eight graph.
\end{theorem}

\paragraph{The first three values.}

Any three eleven-bit strings have total pair distance at most \(22\) since
each position contributes at most two. Three edges would cost 24.
The three active settings commute across players and thus admit a joint
measurement. At most two pairs can win on any outcome. Assigning the
players to the two ends of an edge, with both ends used, attains two.
Restriction to one coordinate gives the same upper bound at every length.

For \(n=2,3\), fix an edge \(u,v\). A player uses \(v\) on every
active position if ever inactive, and \(u\) otherwise. All tests
succeed exactly when the inactive word uses two distinct symbols.
There are \(3(2^n-2)\) such words, a fraction \(2/3\) for \(n=2,3\).
In particular, strategies on independent triples and a residual
block give \(p_n(D)\ge (2/3)^{\lceil n/3\rceil}\).

\subsection{A line inequality for commuting projections}\label{sec:proj}

To compare different words we want a loss projection for each word.
This costs no generality. For a word POVM \((E_a)\) we give the player a
private register with a blank vector orthogonal to the answer labels.
The isometry \(v\mapsto\sum_a E_a^{1/2}v\otimes|a\rangle\) maps the blank
subspace to an orthogonal subspace. The unitary interchanging the two
by this isometry and its adjoint fixes their orthogonal complement.
We merge the register projection for an ordinary outcome \(a_0\) with
the \(\mathrm{blank}\) projection before conjugating the label projections
by this unitary. The extra term then has zero compression to the initial
blank subspace, so the outcome \(a_0\) gives \(E_{a_0}\) just as every other
outcome gives \(E_a\). In particular no extra answer enters the test.
One private register suffices for all questions at a site. The matrix
entries belong to that site's von Neumann algebra, so cross-site
commutation and joint probabilities persist.

For each word \(w\in\{0,1,2\}^4\), let \(F_w\) be the projection
of losing at least one test. A combinatorial line has three words,
obtained by filling a nonempty common set of wildcard positions by
the same symbol \(i=0,1,2\). On every such line \(\ell\),
\[
    0\le \sum_{w\in\ell}F_w-I\le 2I . \tag{16}\label{eq:16}
\]
The point is that at any wildcard position each player sees the
\emph{same whole question word} in the two fillings where that player
is active. Thus the three active measurements admit a joint projective
measurement. Triangle-freeness forces some pair to fail at this position
on every joint outcome. The failure projection for each pair is bounded
by the corresponding \(F_w\): it ignores the inactive player and the other
tests. Summing gives the lower bound. The upper bound follows from
\(F_w\le I\). Only the active measurements had to commute; the three
projections \(F_w\) on the line need not.

For a fixed strategy write \(\langle T\rangle=\langle\psi,T\psi\rangle\)
and \(\epsilon=2/3-\Pr(\text{all four pass})\). Then \(\sum_w\langle F_w\rangle=27+81\epsilon\).
For \(r\in\{0,1,2\}^3\) form the vector in the direct sum of three
copies of the Hilbert space
\[
    v_r=\big((F_{rt}-I/3)\psi\big)_{t=0,1,2}.
\]
The projection identity \((F-I/3)^2=F/3+I/9\) and the last-coordinate
line give \(\|v_r\|^2\ge2/3\). For every line \(L\) in the first
three letters put \(D_t=\sum_{r\in L}F_{rt}-I\). Then
\[
 \left\|\sum_{r\in L} v_r\right\|^2
   =\sum_t\langle D_t^2\rangle
   \le2\sum_t\langle D_t\rangle
   =2\sum_{r\in L}\left(\sum_t\langle F_{rt}\rangle-1\right)
   \le162\epsilon . \tag{17}\label{eq:17}
\]
We used \eqref{eq:16} on the three horizontal and all 27 vertical lines.
The deficits in the last sum are nonnegative and total \(81\epsilon\)
over all \(r\).

We need a vector whose norm stays large under averaging. Averaging
\(v_r\) over permutations of the three positions and the global swap of
1 and 2 fixes the vector at \(000\), and the triangle inequality preserves
\eqref{eq:17}. Denote the averages at \(000,001,011,012,111,112\) by
\(a,b,c,d,e,f\), respectively. Each of the following line sums has norm
at most \(\sqrt{162\epsilon}\).
\[
\begin{array}{cr@{\quad}l@{\qquad\qquad}cr@{\quad}l}
 \toprule
 L& &\text{Sum}&L&&\text{Sum}\\
 \midrule
 00{*}&A& a+2b       &12{*}&D&d+2f\\
 01{*}&B& b+c+d      &0{*}{*}&E&a+2c\\
 11{*}&C& c+e+f      &{*}{*}{*}&G&a+2e\\
 \bottomrule
\end{array}
\]
The identity \(6a=3E+2G+A-4C+2D-2B\) gives
\[
    2/3\le\|a\|^2\le(14/6)^2\,162\epsilon ,
\]
so \(\epsilon\ge1/1323\). This proves the four-copy upper bound.
It applies to \(p_n\) for \(n\ge4\) by marginalization.

\subsection{The four-copy strategy and the classical optimum}\label{sec:label}

A player can use the same lookup table at every active position.
Deleting that position leaves three local inactivity bits. Read in
their original order, first bit least significant, they index the
following eleven-bit replies, written as decimal integers.

\begin{center}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
Player / mask & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
0 & 0 & 144 & 640 & 303 & 528 & 1455 & 879 & 495\\
1 & 688 & 255 & 1005 & 423 & 1854 & 315 & 813 & 1935\\
2 & 1088 & 1495 & 1997 & 1481 & 1885 & 1307 & 1799 & 831\\
\bottomrule
\end{tabular}
\end{center}
For example, at the first position of \(0001\), players \(1,2\)
use masks \(4,0\) and return \(1854,1088\), respectively.
Their bitwise XOR has weight eight. Checking the four positions
of each of the \(81\) words gives precisely the \(52\) nonconstant
words whose sum is nonzero modulo three. The table was found by
finite constraint solving. Only the displayed integers enter the
verification.

Conversely, the winning words of a deterministic strategy contain no
combinatorial line: the three active replies would form a triangle.
The maximum size of a line-free set here is \(c_{4,3}=52\)
by Polymath~\cite{Poly}. We include a short proof of the upper
bound. Write \(B\) for the losing words. Every line meets \(B\). Every direction of single-coordinate
lines partitions the cube into 27 lines. If \(|B|\le28\), enlarge it
to size 28. Each direction now has exactly one double-hit line and
every other line meets \(B\) once. For each coordinate the three
slices have sizes \(10,9,9\) in \(B\), since each must meet nine
lines in another direction. Let \(w\) select the size-ten slice in
every coordinate. Every double-hit line passes through \(w\), as
it must be contained in the size-ten slice at each fixed coordinate.

If \(w\notin B\), two of its four symbols must still agree. In the
corresponding plane through \(w\), counting three parallel lines gives
four points of \(B\). The two central lines already account for all four,
so the equal-symbol diagonal misses \(B\), a contradiction. Thus deleting
\(w\) leaves exactly one hit on every axis line.

Such a set is the graph of a function on \(\F_3^3\)
that permutes each univariate input. Every permutation of three
symbols is affine with nonzero slope. The slope in one input is
the difference of two slices, affine separately in each other
input. Since it never vanishes, it is constant in each of them.
Subtract the three linear terms to see that the function is affine.
Hence the graph has equation \(\sum_i c_i x_i=d\) with all four
coefficients \(c_i=\pm1\). If there are opposite coefficients take
that pair of wildcard positions. Otherwise take any three. Their
coefficient sum is zero, and at least one position remains fixed.
At least two disjoint lines of this direction miss the graph
(choose fixed letters with sum weighted by the \(c_i\)'s unequal
to \(d\)). Adding \(w\) cannot hit both. This contradiction proves
\(|B|\ge29\). Randomization cannot improve the deterministic optimum.

The gap in \eqref{eq:15} is a finite-length result. The line argument gives
no upper product inequality for disjoint blocks.

\subsection{An asymptotic upper bound of one half}\label{sec:chain}

To go beyond four copies we average over lines rather than split the
word into blocks. For every triangle-free graph, including the eleven-bit example, this gives
\[
 p_n\le \tfrac12+O(n^{-1/4}),\qquad
    \lim_{n\to\infty}p_n\le\tfrac12 . \tag{18}\label{eq:18}
\]
Squaring the line inequality introduces inner products between pairs
of points. The points on a line are dependent. We choose the line so
that, up to a small error, each pair looks like two independent draws
conditional on a random chain. This will give a lower bound by Jensen.

For each word \(w\) write \(P_w=I-F_w\) for its full-win projection,
\(u(w)=P_w\psi\), and \(p=\E_w\|u(w)\|^2\) under uniform
words. Then \(\|\E_w u(w)\|\ge p\), by taking the inner
product with \(\psi\). The proof of \eqref{eq:16} works at every length.
On any line, \(S=\sum_i P_{w_i}\) satisfies \(0\le S\le 2I\).
Hence \(S^2\le2S\), or
\[
  2\sum_{i<j}\re\langle u(w_i),u(w_j)\rangle
    \le\sum_i\|u(w_i)\|^2. \tag{19}\label{eq:19}
\]

\paragraph{The number of wildcards.}
For an integer \(1\le m\le n/4\) let \(U,V\) be independent and uniform
on \(\{0,\ldots,m-1\}\). Their separation \(d=|U-V|\) will be the length
of a step along a chain. We choose \(d\) wildcard positions uniformly
and fill the rest with independent uniform symbols. Write \(w_i\) for
the filling by symbol \(i\). When \(d=0\) all three words coincide, so
the left side of \eqref{eq:19} exceeds its right side by at most 3.

\paragraph{A binomial shift estimate.}
We use total variation in the convention of minimum mismatch
probability. For finite laws this convention follows by matching
their pointwise minima first. For \(X\sim\Bin(N,b)\),
\(b=1/3,1/2\), the distance to \(X+1\) is its largest point mass
by unimodality and telescoping. For \(N\ge1\) this is at most
\(2/\sqrt N\). Indeed the coefficient integral for any point mass
is bounded by
\[
 \frac1{2\pi}\int_{-\pi}^{\pi}
       \exp(-2Nb(1-b)t^2/\pi^2)\,dt
 \le\frac{\sqrt\pi}{2\sqrt{2Nb(1-b)}} ,
\]
using \(\sin(|t|/2)\ge |t|/\pi\) and the squared modulus of
\(1-b+be^{it}\). Thus adding an independent integer between zero
and \(h\) costs at most \(2h/\sqrt N\) by convexity and telescoping.
Comparing two such random shifts costs the same bound with the
largest possible absolute difference of shifts, by mixing pairs
of fixed shifts.

For fixed \(d\), the number of \(i\)'s in \(w_i\) has law
\(\Bin(n-d,1/3)+d\), compared with
\(\Bin(n-d,1/3)+\Bin(d,1/3)\) for a uniform word,
using independent summands. Conditional on that count the positions
are uniform and the other letters are fair independent alternatives.
Thus each marginal differs from uniform by at most
\(\rho=3m/\sqrt n\).

\paragraph{Coupling a pair to a chain.}
Fix a pair \(i,j\) and call the third symbol \(k\). Along the chain the
positions of the third symbol stay fixed while an initial segment grows.
\begin{enumerate}
\item Each position receives the symbol \(k\) independently with probability \(1/3\).
   We put the \(r\) remaining positions in uniform random order and draw
   \(T\sim\Bin(r,1/2)\) independently given \(r\).
\item At offset \(h\) the letter \(i\) occupies the first \(\min(T+h,r)\)
   positions of this order and \(j\) the rest, giving \(z_h\).
   The two independent offsets \(U,V\) are independent of the chain.
   At offset zero the word is exactly uniform.
\end{enumerate}

Only the real part of the inner product matters, so we may order the
pair by increasing length of the initial \(i\)-segment. For fixed \(U,V\) the
line has \(\Bin(n-d,1/3)\) occurrences of \(k\), against
\(\Bin(n,1/3)\) on the chain. Match these counts at cost at
most \(3m/\sqrt n\), and on a match use the same uniform set of
\(k\)'s. The chain count exceeds \(n/2\) with probability at most
\(8/n\) by the variance bound. Otherwise \(r\ge n/2\).
On the line, the number of common \(i\)'s given the \(k\) positions
is \(\Bin(r-d,1/2)\). On the chain compare this with the
unclipped count \(T+\min(U,V)\). The latter is a binomial of size
\(r-d\) plus an independent shift at most \(d+\min(U,V)\le m\).
The mismatch probability is at most \(4m/\sqrt n\). If counts
match there is no clipping, since the longer segment then has size
at most \(r\). We can then use a common permutation: conditional on
the two counts, the line too partitions the \(r\) positions uniformly
into common \(i\)'s, \(d\) wildcard positions and common \(j\)'s.
This couples the unordered pairs without changing either law.
Thus with \(\eta=8/n+8m/\sqrt n\) the two
expected real inner products differ by at most \(2\eta\).

Given the chain, the expected inner product on its two samples
is the squared norm of the conditional mean. By Jensen this
averages to at least \(\|\E u(z_U)\|^2\). For the sharper
comparison to \(p\), the shift from \(T\) to \(\min(T+U,r)\)
costs at most \(4m/\sqrt n\) for \(r\ge n/2\), by applying the
same clipping map to both counts. The exceptional probability is
at most \(8/n\). Thus the law of \(z_U\) is within \(\eta\) of
uniform. In particular \(\langle\psi,\E u(z_U)\rangle
=\E\|u(z_U)\|^2\ge p-\eta\).
It follows that the expected real inner product on the line is
at least \(p^2-4\eta\), using
\((p-\eta)_+^2\ge p^2-2\eta\).

Averaging \eqref{eq:19} now gives
\[
  6(p^2-4\eta)\le3(p+\rho)+3/m,\qquad
  p\le\tfrac12+8\eta+\rho+1/m .
\]
The second bound uses \(2p^2-p\ge p-1/2\). Balancing the cost of
an empty wildcard set against the shifts gives \(m=\lfloor n^{1/4}\rfloor\)
for large \(n\). This proves \eqref{eq:18} uniformly. Marginalization gives the limit.

\paragraph{What the line inequality alone permits.}
For any \(n\), take orthonormal vectors \(e_*\) and \(e_w\), one
\(e_w\) for each ternary word. Let \(P_w\) project onto
\((e_*+e_w)/\sqrt2\) and set \(F_w=I-P_w\).
On a line the three unit directions have Gram matrix
\((I+\mathbf{1}\mathbf{1}^{\mathsf T})/2\), with
\(\mathbf{1}=(1,1,1)^{\mathsf T}\). Its largest eigenvalue is
two, so \(\sum_{w\in\ell}P_w\le2I\), as required by \eqref{eq:16}.
Yet \(\langle e_*,P_we_*\rangle=1/2\) for every \(w\).
These projections demonstrate the limitation of \eqref{eq:16} alone.
They do not give local measurements for \(D\).

\section{A strict asymptotic drop for finite games}\label{sec:limit}

The graph entered the line argument only through a bound on a sum of
winning projections. For a general game the one-copy value bounds the
weighted sum instead. On squaring, the diagonal terms have total weight
equal to the collision probability of the question law.

\begin{theorem}[Asymptotic drop]\label{thm:drop}
Let \(G\) be a finite Boolean game with
positive question weights \(\pi_i\) on its supported records
\(i\in S\). Suppose \(|S|\ge2\) and every record has a winning
reply. Set
\[
     \kappa=\sum_{i\in S}\pi_i^2,\qquad v=p_1(G),\qquad
     L(G)=\lim_n p_n(G).
\]
Then
\[
    L(G)\le\frac{v-\kappa}{1-\kappa}. \tag{20}\label{eq:20}
\]
\end{theorem}
Here \(v\ge\max_i\pi_i\ge\kappa\) by playing for a fixed record.
For \(v<1\) the drop from \(v\) is at least
\(\kappa(1-v)/(1-\kappa)>0\). In the triangle-free graph case
with an edge, \(\kappa=1/3,\ v=2/3\), so \eqref{eq:20} gives the same
limit bound as \eqref{eq:18}.

\begin{proof}
The projective dilation of Section~\ref{sec:proj} gives a full-win projection
\(P_w\) for each question word \(w\). We sample a line as in
Section~\ref{sec:chain} with \(m=\lfloor n^{1/4}\rfloor\), drawing the background
records independently from \(\pi\). Write \(w_i\) for the word with every
wildcard filled by record \(i\). For a genuine line we claim that
\[
    R=\sum_i\pi_i P_{w_i}\le v I .
\]
Indeed, at any one wildcard coordinate a player's local input determines
that player's inputs at every wildcard. With the background fixed, the
player can reconstruct the entire local word without knowing the other
inputs. Reading the answer at this coordinate therefore defines a valid
one-copy measurement. For each filling the full-win projection is bounded
by the projection of winning this one test. The weighted mean of the
latter projections has norm at most \(v\), since the same measurements
can be used with any unit vector. This is the only place where the
one-copy value enters.

\paragraph{Nonuniform sampling.}
For each fixed symbol \(i\), the number of occurrences in
\(w_i\) at fixed \(d\) is \(\Bin(n-d,\pi_i)+d\). Given their
locations, the rest are independent with law \(\pi\) conditioned
off \(i\). The coefficient integral in Section~\ref{sec:chain} works for every
fixed \(0<b<1\), with a constant depending on \(b\).
Consequently the marginal differs from \(\pi^{\otimes n}\) by
\(O_\pi(m/\sqrt n)\).

For \(i\ne j\) put \(s=\pi_i+\pi_j\), \(b=\pi_i/s\). On the
comparison chain first choose the positions outside \(\{i,j\}\)
with independent probability \(1-s\), labeling them by the
conditional law there. If \(s=1\) there are no such positions.
On the remaining \(r\) positions take a uniform permutation and
\(T\sim\Bin(r,b)\), using the same offsets and clipping rule.
The law at offset zero is \(\pi^{\otimes n}\).
The outside count on a line is \(\Bin(n-d,1-s)\), matching
the chain count up to \(O_\pi(m/\sqrt n)\) in total variation
(exactly for \(s=1\)). Conditional on the count, both experiments
use the same uniform outside set and the same conditional labels.
Except with probability \(O_\pi(1/n)\) on the chain,
\(r\ge ns/2\). The count of common \(i\)'s on the line is
\(\Bin(r-d,b)\) and the shorter chain segment before clipping
has this law shifted independently by at most \(m\). For large \(n\),
\(r-d\ge ns/4\) on the good set. Matching the counts and the
permutation as in Section~\ref{sec:chain} costs \(O_\pi(m/\sqrt n+1/n)\)
in all. The shifted marginal on the chain has the same order of
error. These estimates hold for the unordered pair, sufficient
for real inner products.

For \(u(w)=P_w\psi\) and success probability \(p\) under the product
law, the chain Jensen argument now gives
\[
 \E\|u(w_i)\|^2=p+O_\pi(n^{-1/4}),\qquad
 \E\re\langle u(w_i),u(w_j)\rangle
    \ge p^2-O_\pi(n^{-1/4})\quad(i\ne j).
\]
The bound \(R^2\le vR\) incurs an error of at most \(1/m\) in expectation
for the empty wildcard set. On expanding \(R^2\) the diagonal
terms retain the full projection norms, giving
\[
    \kappa p+(1-\kappa)p^2
    \le v p+O_\pi(n^{-1/4}). \tag{21}\label{eq:21}
\]
The estimates are uniform over all dimensions and strategies.
Take strategies within \(1/n\) of \(p_n(G)\) and let \(n\) tend
to infinity. If \(L(G)>0\), divide by it to obtain \eqref{eq:20}.
If it vanishes, the conclusion follows from \(v\ge\kappa\).
\end{proof}

\paragraph{Reweighting and blocks.}
If some supported question has no perfect reply, the product of the
coordinatewise maximum acceptance probabilities already has exponentially
small expectation. A one-record game with a perfect reply is trivial.
In every other case even a probabilistic verifier has the same limiting
value as its Boolean table of perfect cells under \emph{any} positive law
on the same support. Indeed,
for two such Boolean laws use the flag argument of Section~\ref{sec:forms}
in each direction, taking \(d=\min_i\mu_i/\pi_i>0\) to compare
\(\mu\) to \(\pi\) and interchanging them for the other direction. The binomial
averages of the comparison values converge to their limit, since
the selected count tends to infinity in probability. For a
probabilistic verifier with an imperfect cell the same upper comparison
uses \(d\eta\), and testing only perfect cells gives a lower comparison.
Thus \eqref{eq:20} may use any such law and the corresponding Boolean
one-copy value. In particular the latter under the original law
is at most the original one-copy value.

We may also take the perfect-cell game on a fixed block of \(h\)
questions as the base game. Marginalizing the last coordinate gives
monotonicity \(p_{n+1}\le p_n\), so the subsequence \(p_{hn}\) has
the same limit as the full sequence and a bound along this subsequence
bounds \(L(G)\). Under the product law we obtain
\[
    L(G)\le\frac{p_h(G)-\kappa^h}{1-\kappa^h}
\]
for the Boolean game. As \(h\) increases, the collision weight
\(\kappa^h\) tends to zero. Thus blocking does not iterate the same
strict drop at a fixed collision weight. In particular, \eqref{eq:20} leaves
open whether \(p_n(D)\) tends to zero, as well as the general
three-player commuting-operator parallel repetition conjecture.

\appendix

\section{The commutant construction}\label{sec:modular}

In Section~\ref{sec:copy} the second group must commute with the first
and the pairing between them must be positive even for a nontracial
state. We derive the part of Tomita--Takesaki theory~\cite{Takesaki}
that gives both properties, following the resolvent argument of Wu and
Peng~\cite{WP}. Here \(J\) denotes modular conjugation. Inner products
are conjugate linear in the first variable and linear in the second.

\paragraph{Bounded approximation.}
We use polar decomposition, the spectral theorem and compactness of
bounded operator balls in the weak operator topology. The last follows by
taking a subnet on all bounded matrix entries. For a unital
self-adjoint algebra its strong closure is its bicommutant. On any
finite tuple the projection on the closed diagonal algebra orbit is
a matrix over the commutant. It therefore commutes with the diagonal
action of a bicommutant element, giving simultaneous approximation.
For bounded approximation, let \(a\) be a self-adjoint contraction
in the strong closure of a unital \(C^*\)-algebra. In Kaplansky's
density argument the function
\(f(t)=2t/(1+t^2)\) has an inverse branch on \([-1,1]\) given by
\(g(s)=(1-\sqrt{1-s^2})/s\) for \(s\ne0\), with \(g(0)=0\).
We can approximate \(g(a)\) strongly by self-adjoint elements \(b_i\)
of the algebra by symmetrizing weak approximants and taking convex
combinations on finite tuples. The approximants need not be uniformly
bounded, but their resolvents at \(\pm i\) are. The resolvent identity
therefore gives strong convergence of the resolvents. Their sum
\(f(b_i)\) is a contraction and converges strongly to \(a\). Taking real
and imaginary parts gives bounded approximation for general elements.
This proves the weakly compact ball criterion for a norm-closed algebra
used in Section~\ref{sec:copy}.

\paragraph{The two Tomita operators.}
Let \(\Omega\) be cyclic and separating for \(M\). It is also cyclic
and separating for \(M'\), since the projection onto
\(\overline{M'\Omega}\) belongs to \(M\) and fixes \(\Omega\), and
an operator of \(M'\) killing \(\Omega\) kills \(M\Omega\).
The antilinear operator \(S_0 x\Omega=x^*\Omega\) on \(M\Omega\)
is closable since its adjoint contains the corresponding operator
on \(M'\Omega\). Denote its closure by \(S\). In fact that latter
operator has closure \(S^*\). If \(S^*\xi=\eta\), the operator
\(T(x\Omega)=x\xi\) satisfies
\[
 \langle x\xi,y\Omega\rangle=\langle\xi,S_0(y^*x\Omega)\rangle
     =\langle y^*x\Omega,\eta\rangle=\langle x\Omega,y\eta\rangle .
\]
Thus \(T^*\) is defined on \(M\Omega\) with \(T^*y\Omega=y\eta\),
so \(T\) is closable. Its closure commutes with every unitary in
\(M\). Consequently both the partial isometry in its polar decomposition
and the spectral projections of its absolute value belong to
\(M'\). Truncating the absolute value gives \(T_j\in M'\) with
\(T_j\Omega\to\xi,\ T_j^*\Omega\to\eta\) by the spectral theorem.
This simultaneous approximation proves the graph assertion.

The graph of \(S\) is invariant under interchange of its coordinates.
Consequently \(S^{-1}=S\). Uniqueness of the polar decomposition
applied to the inverse gives
\(S=J\Delta^{1/2}\), where \(J\) is an antiunitary involution,
\(\Delta=S^*S\) is injective and \(J\Delta J=\Delta^{-1}\).
Also \(S^*=J\Delta^{-1/2}\), \(J\Omega=\Omega\) and
\(\Delta\Omega=\Omega\). Write \(D=\log\Delta\).

\paragraph{A resolvent vector in the algebra orbit.}
Fix \(a'\in M'\) and \(r>0\). We need an element \(y\in M\) with
\(y\Omega=(r+\Delta)^{-1}a'\Omega\), not just an approximation by orbit
vectors. The point is that the resolvent vector uniquely minimizes
\[
       r\|\xi\|^2+\|S\xi\|^2-2\re\langle\xi,a'\Omega\rangle.
\]
We approximate the minimizer in graph norm by \(b\Omega\). To get a
uniform bound we write \(b=w|b|\) and clip the absolute value at
\(C>\|a'\|/(2\sqrt r)\). The removed part is \(d=w(|b|-C)_+\). Write
\(u=\langle\Omega,|d|\Omega\rangle,\ v=\langle\Omega,|d^*|\Omega\rangle\).
The quadratic terms decrease by at least \(2C(ru+v)\) by the
scalar inequality \(t^2-\min(t,C)^2\ge2C(t-C)_+\) for the two
absolute values. Here \(d=w|d|\), and \(w,|d|\in M\) commute with
\(a'\). Moving \(w\) from the first entry of the inner product to
the second and splitting \(|d|\) gives
\[
  \langle d\Omega, a'\Omega\rangle
    = \langle |d|^{1/2}\Omega, a'|d|^{1/2}w^*\Omega\rangle .
\]
The two squared norms are
\[
 \big\||d|^{1/2}\Omega\big\|^2=u,\qquad
 \big\||d|^{1/2}w^*\Omega\big\|^2
  =\langle\Omega,w|d|w^*\Omega\rangle
  =\langle\Omega,|d^*|\Omega\rangle=v .
\]
Hence the change in the linear term is at most
\(2\|a'\|\sqrt{uv}\). Since \(ru+v\ge2\sqrt{ruv}\), the choice
of \(C\) makes this at most the decrease of the quadratic terms.
The clipped sequence is still minimizing. The excess over the minimum
dominates \(r\) times the squared distance to the minimizer.
A weak operator cluster point of the clipped sequence gives \(y\).

\paragraph{The resolvent identity.}
Testing the resolvent equation on \(z\Omega\) gives
\(\phi(z^*a')=r\phi(z^*y)+\phi(yz^*)\), where \(\phi\) is the
vector state. Substitute \(z^*=b^*c\). For \(u=b\Omega,v=c\Omega\)
this reads
\[
      \langle u,a'v\rangle
    =r\langle u,S y^* S v\rangle+\langle S y S u,v\rangle .
\]
For \(u,v\) also in the domain of \(S^*\), moving the outer \(S\)
across gives, with \(B=J y^* J\),
\[
 \langle u,a'v\rangle=
   r\langle\Delta^{-1/2}u,B\Delta^{1/2}v\rangle+
     \langle\Delta^{1/2}u,B\Delta^{-1/2}v\rangle . \tag{A.1}\label{eq:A.1}
\]
The identity extends to the joint domain of \(\Delta^{\pm1/2}\).
Indeed, \((1+\Delta)^{-1}M'\Omega\) lies in the test domain by the
minimization argument and is a core for the joint graph norm.
To see the core property, we first cut off to bounded \(D\)-spectrum.
We then approximate \((1+\Delta)\xi\) in the \(\Delta^{-1/2}\) graph
norm by \(M'\Omega\) and apply \((1+\Delta)^{-1}\).

\paragraph{Fourier inversion.}
We claim that \eqref{eq:A.1} yields the weak integral
\[
      B=\frac1{2\sqrt r}\int_{\mathbb R}
    \frac{e^{-it\log r}}{\cosh(\pi t)}
    e^{itD} a'e^{-itD}\,dt . \tag{A.2}\label{eq:A.2}
\]
The sign of the Fourier phase can be read off on a bounded spectral
interval. At left and right spectral values \(s,u\), \eqref{eq:A.1} has multiplier
\(r e^{(u-s)/2}+e^{(s-u)/2}\). Its reciprocal is the multiplier
in \eqref{eq:A.2}, since \(\int e^{itx}/\cosh(\pi t)\,dt=1/\cosh(x/2)\).
For the last identity integrate over a rectangle of height \(i\).
The top and bottom contribute \(1+e^{-x}\) times the real line
integral, the vertical sides vanish and the pole at \(i/2\) gives
\(2e^{-x/2}\). To justify the multiplier computation, compress
both sides of \eqref{eq:A.1} to a bounded spectral interval for \(D\).
Approximate the compressed \(D\) in norm by finite spectral step
operators. For each approximation form the right side of \eqref{eq:A.1}
with the compressed \(B\) held fixed. Inverting block by block gives
\eqref{eq:A.2} for that approximating right side. These right sides converge
in norm to the compression of \(a'\), so dominated convergence
gives the integral identity on the interval. Increasing the interval
gives \eqref{eq:A.2} weakly.

For every \(r>0\) the left side belongs to \(JMJ\). For any weak-operator
continuous functional annihilating this space, the scalar function
obtained by applying it to the conjugated operator and dividing by the
hyperbolic cosine is continuous and integrable. Its Fourier transform
vanishes at every \(\log r\). By Gaussian inversion and Fubini its convolution
with each Gaussian vanishes, hence so does the function. Separation at \(t=0\)
gives \(M'\subseteq JMJ\). Applying the same argument to \(M'\)
with polar data \(J,\Delta^{-1}\) gives \(M\subseteq JM'J\)
and hence \(JMJ\subseteq M'\).
We conclude that \(JMJ=M'\), as used in Section~\ref{sec:copy}.

\section*{Verification}
\addcontentsline{toc}{section}{Verification}
\subsection*{Finite calculations}\addcontentsline{toc}{subsection}{Finite calculations}
The companion program \texttt{verify.py} uses integer and rational
arithmetic. It enumerates the maximal tables in Section~\ref{sec:tables}
and checks the orbit representatives and every column of the \(71\)
certificates, including the reinstated labels. It also checks the
reductions for the three other representatives, each single-cell
deletion of full three-player parity, and the ten-term inequality
and attaining law of Section~\ref{sec:six}. For the Hamming game it
checks the \(81\) words of the four-copy strategy, the line identities
and the finite hyperplane calculation. Section~\ref{sec:label} gives
the proof of the line-free upper bound.

Further checks cover the ordered reflection identities, the one-copy
constants, the GHZ product strategy through length four and the two
classical optima in Section~\ref{sec:one}. The program tests two copying
steps on a two-dimensional example with noncentral density and the
subset identities for \(3\le k\le7\). It checks the distance graph's
spectrum and common neighbors, counting scores for fixed replies and
finite instances of the line and chain laws, including nonuniform laws.
These computations do not optimize over unrestricted commuting strategies.

\subsection*{Formalization}
\addcontentsline{toc}{subsection}{Formalization}
The accompanying Lean 4 archive \texttt{ParityPlaneParRep} formalizes the
numbered statements of this paper. Its measurements act on an arbitrary
complex Hilbert space and need only commute across players. The archive's
\texttt{SCOPE.md} relates the statements to their proofs.

\section*{AI Disclosure}
\addcontentsline{toc}{section}{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\end{document}